\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,etoolbox,float}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{xurl}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\T}{\mathbb T}

\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{research}{Question}

\title[Mapping degrees and prime support]{Self-mapping degrees with prescribed prime support and simultaneous domination by divisibility}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Self-mapping degrees with prescribed prime support and simultaneous domination by divisibility}}

\newcommand{\N}{\mathbb N}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\supp}{supp}
\providecommand{\Mat}{\mathrm M}
\providecommand{\tor}{\mathrm{tors}}
\providecommand{\R}{\mathbb R}
\providecommand{\SL}{\mathrm{SL}}
\providecommand{\diag}{\operatorname{diag}}
\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{research}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\begin{document}
\begin{abstract}
The nonzero self-mapping degrees supported on a prescribed finite set of primes are exactly the computably enumerable multiplicative monoids of signed integers with that support restriction. Dimension, fundamental group and integral homology can be fixed for each prime set. Already in dimension $22$, equality and inclusion are $\Pi^0_2$-complete on examples with two primes and no prime degree. A monoid with $k$ generators occurs in dimension $4+k$. Every infinite geometric progression occurs, with zero, between two closed eight-manifolds, answering Problem~1.8 of Neofytidis, Wang and Wang for infinite progressions. More generally a circle bundle product multiplies the entire degree set by a prescribed integer. Within three additional dimensions it realizes every countable domination order with finite principal lower sets while preserving any realizable self-degree set.
\end{abstract}
\maketitle
\tableofcontents
\section*{Three realization problems}
A self-degree set is closed under multiplication. Restricting its prime
support to a finite set leaves exactly one further effective condition,
computable enumerability. Theorem~\ref{vD27:thm:main} gives the classification,
including signed degrees. Corollary~\ref{vD27:cor:hierarchy} measures the
complexity of recognizing these sets even in dimension $22$.

There are two complementary geometric constructions. For a small number
of generators, independent circle directions give dimension $4+k$.
For infinitely many generators on fixed prime support, a word construction
stores the valuation vectors in a fixed number of rational matrices.
Between different manifolds the circle bundles of Theorem~\ref{vD26:thm:scale}
allow simultaneous control of all ordered pairs. In particular they solve
the initial-term problem for geometric progressions.

\part{Few generators and low dimension}

\section{Realization}
Write $D(M,N)$ for the signed degrees of continuous maps between connected closed oriented manifolds of the same dimension. For sets of integers, $S_1\cdots S_k$ denotes the set of products $s_1\cdots s_k$ with $s_i\in S_i$. Put $\T^k=(\mathbb R/\Z)^k$.
\begin{theorem}\label{v238:t:main}
Fix $k\ge1$ and computably enumerable subgroups $H_1,\ldots,H_k\le\Q^\times$. There is a closed connected oriented smooth $(4+k)$-manifold $X$ fibred over $\T^k$. For $\mathbf m=(m_1,\ldots,m_k)$ of positive integers let $X_{\mathbf m}$ be the pullback by multiplication by $m_i$ in coordinate $i$. For all such $\mathbf m,\mathbf n$,
\[
 D(X_{\mathbf m},X_{\mathbf n})=\{0\}\ \cup\ 
 \left\{\prod_{i=1}^k c_i:\ 
 c_i\in\Z\setminus\{0\},\quad n_ic_i/m_i\in H_i \text{ for every }i\right\}.
\]
Every displayed product has a smooth regular covering representative with deck group $\bigoplus_i\Z/|c_i|$. When $k$ is fixed, the fibre four-manifold and the fundamental group of every total space can be chosen independently of all $H_i,\mathbf m,\mathbf n$.
\end{theorem}
\begin{corollary}\label{v238:c:monoid}
If $S$ is generated multiplicatively by nonzero integers $r_1,\ldots,r_k$, some $X^{4+k}$ satisfies $D(X,X)=\{0\}\cup S$.
\end{corollary}
\begin{proof}
Take $H_i=\langle r_i\rangle$. Its intersection with the nonzero integers consists exactly of the nonnegative powers of $r_i$, also for $r_i=-1$ or $1$. Apply Theorem~\ref{v238:t:main}.
\end{proof}
\begin{center}\small
\begin{tabular}{@{}p{.31\linewidth}p{.53\linewidth}@{}}\toprule
Choice of subgroups & Nonzero self-degrees\\\midrule
$\langle4\rangle,\langle8\rangle$ & $\{2^{2a+3b}:a,b\ge0\}=\{1,4,8,16,\ldots\}$.\\
$\langle p^{s_1}\rangle,\ldots,\langle p^{s_k}\rangle$ & $p^n$ for $n$ in the prescribed additive submonoid $\langle s_1,\ldots,s_k\rangle$ of $\Z_{\ge0}$.\\
Arbitrary c.e. $H_i\le\Q^\times$ & $(H_1\cap\Z)\cdots(H_k\cap\Z)$, with the signs of the factors retained.\\\bottomrule
\end{tabular}
\end{center}
Every additive submonoid of $\Z_{\ge0}$ is finitely generated: if $b$ is its smallest positive member, take $b$ and the least represented integer in each nonempty residue class modulo $b$. Thus Corollary~\ref{v238:c:monoid} covers \emph{all} multiplicatively closed sets of powers of one prime that contain one. The finite-generator result is an affirmative class for the self-mapping realization question of Neofytidis, Sun, Tian, Wang and Wang \cite[Problem 1.5]{NSTWW}.

In the two-generator example, the rectangular tower distinguishes the two factors of an allowed determinant. Take $H_1=\langle4\rangle$, $H_2=\langle8\rangle$, $\mathbf m=(2,1)$ and $\mathbf n=(1,1)$. For a map to the base, Theorem~\ref{v238:t:main} gives
\[
           c_1/2\in\langle4\rangle,\quad c_2\in\langle8\rangle,
           \qquad c_1c_2=2\cdot4^a8^b\quad(a,b\ge0).
\]
Thus $2$ occurs from this double cover to the base although it is absent among the self-degrees of the base. The disjoint sections used below preserve the two conditions on $c_i$ separately before the top-dimensional degree takes their product.

\section{Sections of a torus bundle}
Section~\ref{v238:app:markers} constructs the group and verifies its four-manifold input. One fixed finitely presented group $\Gamma$ is complete, Hopfian, freely indecomposable, and has finite abelianization. For any list of $k$ computably enumerable rational subgroups there are infinite-order $a_1,\ldots,a_k\in\Gamma$ with
\begin{equation}\label{v238:eq:rows}
 a_i^u\sim a_j^v\quad\Longleftrightarrow\quad i=j\text{ and }v/u\in H_i
 \qquad(uv\ne0),
\end{equation}
where $\sim$ denotes conjugacy. The labels must be distinct even for equal subgroups. This follows directly from the simultaneous construction there: start with $bc^{e+1}$ in the free group $F(b,c)$ and add HNN letters conjugating indicated pairs of powers within row $e$. Different rows have abelianizations on distinct rational lines in the free base. Britton reduction forces every pinch of a conjugator to remain in the same row. Every subsequent embedding preserves conjugacy of these powers. Use distinct program indices for repeated subgroups.

Let $B_0$ be the boundary of a regular neighbourhood in $\mathbb R^5$ of a presentation complex for $\Gamma$. It is a closed spin four-manifold with $\pi_1B_0=\Gamma$. Let $Q$ be a fake projective plane, put $L=\pi_1Q$ and $B=B_0\#Q$. The class $[Q]$ has positive simplicial norm, and every automorphism of $L$ preserves $[Q]$ (the real intersection form has rank one). The group
$G=\pi_1B=\Gamma*L$ is centreless and Hopfian, has finite abelianization, and every automorphism preserves the conjugacy classes of the two factors. On $\Gamma$ every automorphism is inner up to this identification. The proof of these properties is in Section~\ref{v238:app:markers}.

Take disjoint smooth circles $\gamma_i:\T^1\to B_0\setminus D^4\subset B$ representing the $a_i$. Disjointness follows by general position. In $B\times\T^k$ form the $k$ disjoint sections
\[
 t\longmapsto(\gamma_i(m_i t_i),t).
\]
Give each its vertical normal framing pulled back from the closed-lift spin framing of $TB_0$ along the loop. Namely, this oriented frame lifts to the spin frame bundle along a closed loop. This specifies one homotopy class of framings on the circle, compatible with pullback by every signed power. Put $P=S^2\times S^2$ with punctured version $P^\circ$. For each framed section replace its tubular neighbourhood $D^4\times\T^k$ by $P^\circ\times\T^k$, with the oriented connected-sum gluing in each fibre. This yields $X_{\mathbf m}$ with common fibre $Y=B\#kP$. It is the rectangular cover of $X=X_{(1,\ldots,1)}$ of the asserted indices.

Removing the sections of codimension four preserves the fundamental group by general position. On each new piece the inclusion of the interface induces an isomorphism on fundamental groups. Thus $\Delta=\pi_1X_{\mathbf m}=G\times\Z^k$, and the projection to time identifies $H^1(\T^k;\Z)$ with $H^1(X_{\mathbf m};\Z)$. Let $F_{\mathbf m}$ be the oriented four-dimensional fibre class, Poincar\'e dual to the product of the time classes. There is a map $\rho_{\mathbf m}:X_{\mathbf m}\to Q$ obtained by pinching the inserted punctured pieces into disks, projecting to $B$ and pinching out $B_0$. It induces the same group projection $G\times\Z^k\to L$ in the normalized coordinates of each cover, and $(\rho_{\mathbf m})_*F_{\mathbf m}=[Q]$.

In particular $\|F_{\mathbf m}\|_1>0$. Its value is independent of $\mathbf m$: the natural covering of $X$ pushes the fibre to $F_{\mathbf 1}$, and transfer takes $F_{\mathbf 1}$ to the sheet number times $F_{\mathbf m}$. The $\ell^1$-norm bounds for pushforward and transfer give equality.

\section{Recovering the integer matrix from a map}
Write $V=H_2(\widetilde B;\Q)$ and let
\[
 J_i(\mathbf m)=\{(a_i^{m_i v_i},v):v\in\Z^k\}\ \subset\ \Delta.
\]
As a $\Delta$-module there is a direct sum decomposition
\begin{equation}\label{v238:eq:module}
 H_2(\widetilde X_{\mathbf m};\Q)
   \cong V\oplus\bigoplus_{i=1}^k
      \Q[\Delta/J_i(\mathbf m)]^{\oplus2}.
\end{equation}
Indeed the lifted old space is $\widetilde B\times\mathbb R^k$. Each interface is $S^3\times\mathbb R^k$, with zero first and second homology, so equivariant Mayer--Vietoris identifies the second homology of the complement with $V$. Each new lifted piece supplies $H_2(P^\circ;\Q)=\Q^2$, on which the stabilizer acts trivially. Lifts are indexed by the displayed cosets. The centre $\Z^k$ acts trivially on $V$. On the $i$th coset set $G$ acts freely and transitively, and a central $v$ acts on that set with all orbits infinite whenever $v_i\ne0$. These assertions follow by writing every coset as $(g,0)J_i$ and using the infinite order of $a_i$.

Let $f:X_{\mathbf m}\to X_{\mathbf n}$ have degree $d\ne0$. It induces an integral matrix $C$ on the torsion-free abelianization $\Z^k$ in time coordinates. Its determinant is nonzero since nonzero degree implies injection on rational cohomology. Naturality of cap product gives
\begin{equation}\label{v238:eq:cap}
   (\det C) f_*F_{\mathbf m}=d F_{\mathbf n}.
\end{equation}
The image of $\pi_1 f$ lies in $G\times C\Z^k$. Lifting to this finite cover of the target makes $d/|\det C|$ an integer. By the equality of the positive fibre seminorms and \eqref{v238:eq:cap}, its absolute value is at most one. Hence $|d|=|\det C|$, and the lift has degree $\pm1$.

A map of absolute degree one induces a surjection on fundamental groups: the image cover must have finite index by its top ordinary homology, and its index divides the degree. Identifying the lattice $C\Z^k$ with $\Z^k$, the lift therefore induces a surjective endomorphism of $G\times\Z^k$. It induces an epimorphism of the quotient by the centre, hence an automorphism by Hopficity of $G$. The component from $G$ to $\Z^k$ is zero, and the epimorphism on the central free abelian group is an isomorphism. In the original target coordinates we obtain
\[
    f_*(g,v)=(\alpha(g),Cv),\qquad \alpha\in\operatorname{Aut}(G).
\]
Composing with the projection to $L$ induces an automorphism of $L$ after projecting from the source and up to conjugation. Since $Q$ is aspherical, $\rho_{\mathbf n}f$ is homotopic to $h\rho_{\mathbf m}$ with $h:Q\to Q$ a homotopy equivalence of degree $+1$. Applying these maps to the fibre in \eqref{v238:eq:cap} gives
\begin{equation}\label{v238:eq:sign} d=\det C. \end{equation}

The lift of $f$ between universal covers is proper of nonzero degree (the signed degree of the finite-cover lift). Indeed the source universal cover is the pullback of the target universal cover along the degree-$\pm1$ lift, by its fundamental-group isomorphism. The compactness of the bases gives properness, and a local-degree computation gives the stated degree. Thus it is surjective on ordinary $H_2$ with rational coefficients: cap a pulled-back compactly supported cohomology class with the locally finite orientation class and use the projection formula.

Fix a target row $j$. Project the homology surjection to one of the $j$th coset modules in \eqref{v238:eq:module}. The source background $V$ has zero image since its image would be fixed by the finite-index central lattice $C\Z^k$. This lattice contains a vector with nonzero $j$th coordinate, whose action has no nonzero finitely supported invariants. Some basis vector of a source coset module, say row $i$, must have nonzero image. Equivariance permits choosing this vector over the identity coset. Its image has finite nonempty support, invariant under the image of $J_i(\mathbf m)$. A point of this support is therefore fixed by some finite-index sublattice $U\le\Z^k$ of the stabilizer. For some fixed $g\in G$ this reads
\begin{equation}\label{v238:eq:stabilizer}
 \alpha(a_i^{m_i v_i})=g a_j^{n_j(Cv)_j}g^{-1}\quad(v\in U).
\end{equation}
Set $v$ equal to a nonzero multiple of $e_h$ in $U$. For $h\ne i$ the left side is one, so $C_{jh}=0$. For $h=i$ the left side has infinite order and $C_{ji}\ne0$. The automorphism $\alpha$ is inner on the marked factor up to conjugation, and the inclusion of the free factor adds no conjugacies. Equation~\eqref{v238:eq:rows} forces $i=j$ and $n_j C_{jj}/m_j\in H_j$. This holds for every $j$. Consequently $C$ is diagonal, and \eqref{v238:eq:sign} gives the asserted necessity for unrestricted continuous maps.

Conversely fix nonzero integers $c_i$ satisfying the stated conditions. Pull back $X_{\mathbf n}$ by $t\mapsto (c_1t_1,\ldots,c_kt_k)$. This signed regular covering replaces the graphs by those with powers $n_i c_i$ and has deck group $\bigoplus_i\Z/|c_i|$. The conjugacy conditions supply free homotopies in the punctured spin summand from $\gamma_i^{m_i}$ to $\gamma_i^{n_i c_i}$. They can be chosen so that distinct loops at a common homotopy time are disjoint: apply transversality relative to the ends to the pairs $(s,x,y)\mapsto(\gamma_{i,s}(x),\gamma_{j,s}(y))$. The diagonal has codimension four and the parameter space has dimension three. The end loops of distinct labels already have disjoint images. Immersions or embeddings of the individual loop powers are unnecessary, since their time graphs are embedded sections. Extend the spin framings along these cylinders. Their restrictions are the selected homotopy classes at the two ends. Pull back the frames by $t\mapsto t_i$, and extend the resulting framed isotopy of the disjoint sections in the vertical fibres to a fibre-preserving ambient isotopy. This identifies the two replaced manifolds by an orientation-preserving diffeomorphism over the identity on $\T^k$. Composition with the signed covering realizes $\prod c_i$. The constant map realizes zero, proving Theorem~\ref{v238:t:main}.

\begin{research}
Is there an absolute dimension in which every finitely generated signed multiplicative monoid occurs as the nonzero self-degree set of a closed smooth manifold?
\end{research}

\section{Products of the five-dimensional examples}
The same degree formula holds on genuine products, in addition to the common-fibre construction above.
\begin{theorem}\label{v238:t:product}
Let $W_{i,m}$ be the five-manifold in the $k=1$ specialization of Section~2 using marker $a_i$ and level $m$. With distinct labels as in \eqref{v238:eq:rows},
\[
 D\left(\prod_i W_{i,m_i},\prod_i W_{i,n_i}\right)
 =\{0\}\cup\left\{\prod_i c_i:c_i\ne0,\ 
 n_i c_i/m_i\in H_i\text{ for all }i\right\}.
\]
\end{theorem}
\begin{proof}
The product fibre class is Poincar\'e dual to all time generators, and it maps onto $[Q^k]$. Its simplicial seminorm is positive: the cross product of bounded top-dimensional classes pairing nontrivially with $[Q]$ pairs nontrivially with $[Q^k]$ \cite{Gromov}. The finite-cover transfer gives equality of the seminorms at all levels. The cap and cover argument of Section~3 again gives a lift of degree $\pm1$, hence an epimorphism of $G^k\times\Z^k$.

On the quotient by the centre this epimorphism permutes the $G$ factors isomorphically. Indeed, $G$ is centreless and directly indecomposable as a nontrivial free product. For the latter property, its free-product Bass--Serre tree is minimal, has trivial edge stabilizers and is not a line. A nontrivial normal subgroup cannot fix a vertex, since its fixed subtree would be invariant under $G$. If the normal subgroup contains a hyperbolic element, any commuting subgroup preserves its axis and acts on it by translations, faithfully by triviality of edge stabilizers. In a decomposition into nontrivial direct factors one factor would thus be cyclic, hence central. A finitely generated group acting on a tree with only elliptic elements has a common fixed point (and the direct factors under consideration are finitely generated). This proves the claim. The projected images of the source factors commute and generate each target $G$. Any such decomposition of a centreless group by commuting subgroups is an internal direct product, so exactly one source factor maps onto each target factor. On that coordinate the epimorphism $G\to G$ is an automorphism. The same source cannot supply two coordinates, since its image on those two would be a graph and could not be the whole product. Thus a permutation $\sigma$ matches the $G$ factors. There is no component from $G^k$ to $\Z^k$, and the map on centres is the isomorphism onto the image lattice. This proves the lift is an isomorphism on fundamental groups.

The K\"unneth formula gives the direct sum of the $H_2$ modules of the factors of the universal cover, whose $H_1$ vanish. As in Section~3, projection onto the $j$th target coset module kills the background and is nonzero on a source coset module $i$. Necessarily $j=\sigma(i)$: if not, a different source $G$ factor fixes this summand and maps onto the target $G$ in row $j$. Its action on the target coset set is free and transitive with infinitely many points, excluding a nonzero finitely supported invariant. The times of every source factor other than $i$ also fix this summand. Thus $C_{jh}=0$ for $h\ne i$. The finite-orbit stabilizer argument as in \eqref{v238:eq:stabilizer} compares powers of $a_i$ and $a_j$ up to an automorphism of their common factor $G$, forcing $i=j$ by \eqref{v238:eq:rows}. Hence both $\sigma$ and the support permutation of $C$ are the identity, and $n_iC_{ii}/m_i\in H_i$. The product of the pinches to $Q^k$ detects sign as in \eqref{v238:eq:sign}, using the orientation-preserving actions of the coordinate automorphisms on $Q$. The converse follows by taking products of the signed covering representatives from Section~3 with $k=1$.
\end{proof}

\section{The scope of the finite product}
The realization theorem proves sufficiency for a class containing every finitely generated multiplicative monoid. The class is strictly smaller than all computably enumerable monoids.
\begin{proposition}\label{v238:p:separation}
For any $b\ge2$, $\{1\}\cup b\mathbb N_{>0}$ is not a product of finitely many sets $H_i\cap\Z$ with $H_i\le\Q^\times$.
\end{proposition}
\begin{proof}
Each factor would itself be contained in the proposed product, since all factors contain one. Thus each nonunit in each factor would be a positive multiple of $b$. Choose a prime $p\nmid b$. In a factorization of $bp^j$ at most one term is a nonunit because $b^2\nmid bp^j$. Hence each of the infinitely many $bp^j$ belongs to one factor. If $bp^i$ and $bp^j$ with $i<j$ belong to the same factor, then its subgroup also contains the integer $p^{j-i}$, contrary to $b\nmid p^{j-i}$. This proves the separation claim. It concerns this representation by products of subgroups; other manifold constructions may have a larger range.
\end{proof}

\section{Simultaneous conjugacy of powers}\label{v238:app:markers}
Enumerate all c.e. rational subgroups by program indices $e$, taking the subgroup generated by the nonzero rationals printed. Membership of $v/u$ is uniformly enumerable, by enumerating finite products and inverses. In $F(b,c)$ put $a_e=bc^{e+1}$. Adjoin a fresh stable letter for every pair $a_e^u,a_e^v$ with allowed ratio. In the base, the abelianizations $(1,e+1)$ imply that conjugacy of nonzero powers forces equality of both label and exponent. In the HNN normal form, each successive Britton pinch must therefore remain at its starting label; the ratios of all exponent changes belong to that label's subgroup. Every requested pair occurs as a defining relation. Killing $b,c$ retracts the HNN extension onto the free group on the stable letters, and no conjugate of a nonzero marked power lies in that free group.
Enumerate the stable letters as $t_s$ and amalgamate their free group with the subgroup generated by $x^{-s}yx^s$ in $F(x,y)$. Conjugacies among marked powers cannot cross the amalgamating subgroup. Eliminating all $t_s$ gives a finitely generated recursively presented group. Apply the conjugacy-preserving embedding of Olshanskii and Sapir \cite{OS} to obtain a finitely presented group $J$.
Bridson and Short's complete Hopfian embedding \cite[Theorem A, Corollary 2.2 and Proposition 5.1]{BS} first enlarges $J$ by free factors and then embeds the enlarged group $J'$ in $\Gamma=A_1*_{F_1}J'*_{F_2}A_2$. The edge subgroups are malnormal in their exterior vertices. Hence a nontrivial central-vertex element cannot acquire a new conjugacy by leaving the central vertex: in the Bass--Serre tree a path between distinct central vertices uses two distinct edges at one exterior vertex, with trivial intersection of stabilizers. The two exterior vertex groups have property FA, generate $\Gamma$, and have nontrivial intersection. Their abelianizations are finite, so $\Gamma$ has finite abelianization. In a free splitting the leaves would fix the same vertex because their common subgroup is nontrivial. Thus $\Gamma$ is freely indecomposable, admits the indicated nontrivial splitting over a free group, and preserves every marked conjugacy just calculated. Taking repeated indices for the same subgroup from distinct programs gives the required distinct labels in \eqref{v238:eq:rows}.

Use a fake projective plane $Q$ \cite{PY}. This closed complex hyperbolic four-manifold is aspherical with positive simplicial volume \cite{Gromov}. Its group $L$ is centreless and Hopfian since it is a nonelementary torsion-free hyperbolic group and a finitely generated linear group. Its rational Betti numbers are those of $\mathbb{CP}^2$, so an automorphism of $L$, realized by a homotopy equivalence of $Q$, preserves orientation by its definite intersection form. A nontrivial reduced splitting of $L$ over a free group would have infinite-index vertex groups, whose fourth homology vanishes by passing to the noncompact covers of $Q$. The edge group has vanishing third homology. Bass--Serre's sequence would then give $H_4(L)=0$, contrary to orientability. In particular $L$ and $\Gamma$ are distinct freely indecomposable groups. Their free product $G=\Gamma*L$ is centreless, has finite abelianization, and is Hopfian by Dey--Neumann \cite{DN}. Each automorphism preserves the two conjugacy classes of free factors, and on $\Gamma$ it is inner after conjugating the factor back, since $\Gamma$ is complete.

\part{Scaling an entire degree set}

\section{Scaling by a prescribed integer}
Write $D(M,N)$ for the set of degrees of all continuous maps of equally dimensional closed connected oriented manifolds. For a fixed oriented closed surface $\Sigma$ of genus $g\ge2$, let $V_e$ denote the oriented principal circle bundle of Euler number $e\ne0$. The orientations are base followed by fibre. Its universal cover is contractible by the homotopy sequence of the fibration. Its fundamental group $\Gamma_e$ is a central extension of $\pi_1\Sigma$ by the infinite cyclic fibre.

\begin{theorem}\label{vD26:thm:scale}
Let $M,N$ be closed connected oriented manifolds of the same dimension.
Choose the genus $g\ge2$ with $2g>b_1(M)$. For every pair of positive integers $u,v$,
\[
 D(M\times V_u,N\times V_v)=
 \begin{cases}
 (v/u)D(M,N),&u\mid v,\\
 \{0\},&u\nmid v.
 \end{cases}
\]
Covering representatives of nonzero degrees on the right give covering representatives on the left.
\end{theorem}
\begin{proof}
Let $f$ have nonzero degree, and write $F$ for its component in $V_v$.
The image on fundamental groups has finite index, since the corresponding
cover would otherwise be noncompact and have zero ordinary top homology.
In $\pi_1\Sigma$ the images of the two domain factors therefore commute
and generate a finite-index subgroup. Exactly one image is nontrivial:
the centralizer of a nontrivial element is cyclic, and two nontrivial
commuting subgroups would generate an abelian group. The image from $M$
cannot have finite index, since then $H_1(M;\Q)$ would surject onto
the first homology of a surface of genus at least $g$. Thus $F_*(\pi_1M)$
lies in the central fibre.

Write $h$ for the restriction to $V_u$. The fibre generator is central
and its image projects to the centralizer of a finite-index surface group,
hence lies in the target fibre. As $V_v$ is aspherical, $F$ is homotopic
to $\mu(\chi,h)$, where $\mu$ is fibre rotation and $\chi:M\to S^1$
induces the resulting homomorphism to the fibre. For the orientation
class $\omega_v$ one has $\mu^*\omega_v=\operatorname{pr}_2^*\omega_v$.
Indeed, represent it by $\theta\wedge\pi^*\sigma$, using an invariant
connection with curvature $v\pi^*\sigma$ up to sign. Rotation adds the
angular form to $\theta$, and $\pi^*\sigma$ is exact. Cupping with the
other component's orientation pullback now gives
\[
 \deg f=\deg(f_N|_{M\times\{y\}})\deg h.
\]
The homomorphism of central extensions for $h$ has base degree $b$ and
fibre multiplier $k$. Naturality of the Euler class gives $uk=vb$.
The bundle spectral sequence gives $\deg h=bk$. A surface self-degree
has absolute value at most one, so nonzero degree forces $u\mid v$ and
$\deg h=v/u$. Conversely the fibrewise quotient by the $(v/u)$th roots
of unity realizes that degree whenever $u\mid v$. Take products with
the prescribed maps.
\end{proof}

\begin{corollary}[A simultaneous divisibility table]\label{vD26:cor:table}
For each closed oriented connected $M$ there are manifolds $M_u$ in
dimension $\dim M+3$ with $D(M_u)=D(M,M)$ and with
$D(M_u,M_v)\setminus\{0\}$ nonempty exactly when $u\mid v$. In that
case it equals $(v/u)(D(M,M)\setminus\{0\})$. Thus every countable poset with finite principal lower sets is
realized by domination among manifolds with one prescribed realizable
self-degree set, in three additional dimensions.
\end{corollary}
\begin{proof}
Take $M_u=M\times V_u$. Assign a different prime $p_x$ to each element
of the poset and give $y$ the index $\prod_{x\le y}p_x$. The identity
has degree one, so divisibility is both necessary and sufficient.
\end{proof}

\begin{research}
Can every countable domination order with finite principal lower sets be realized with a common prescribed self-degree set in just two extra dimensions, even when the original manifold is simply connected?
\end{research}

\section{Geometric progressions and residue classes}
The one-coordinate case of Theorem~\ref{v238:t:main} gives, for each computably enumerable subgroup $H\le\Q^\times$, a closed five-manifold $X$ and oriented connected cyclic covers $X_j\to X$ of index $j$, with $\pi_1(X_j)=G\times\Z$ as in Theorem~\ref{vD26:thm:scale}. It gives
\[
 D(X_m,X_n)=\{0\}\cup\{d\in\Z\setminus\{0\}:nd/m\in H\},
\]
and every nonzero degree has a cyclic covering representative.

\begin{corollary}\label{vD26:cor:progressions}
For every pair of nonzero integers $b,r$ with $|r|\ge2$, the set $\{0\}\cup\{br^k:k\ge0\}$ is the full mapping-degree set of a pair of closed smooth eight-manifolds. When $b=1$ it is the self-mapping degree set of a closed smooth five-manifold.
\end{corollary}
\begin{proof}
Take $H=\langle r\rangle\le\Q^\times$. Its nonzero integers are precisely the nonnegative powers of $r$, with their prescribed signs. Use $X_1$ as both source and target, with $b_1(X_1)=1$. Theorem~\ref{vD26:thm:scale} multiplies its spectrum by $|b|$; reverse the target orientation when $b<0$. An infinite one-sided progression of nonzero integers necessarily has an integral ratio: in lowest terms the denominator to the $k$th power must divide its initial term for every $k$. Every infinite progression of distinct integers thus has the stated form up to reindexing.
\end{proof}
This answers the infinite case of Neofytidis--Wang--Wang, Problem 1.8 \cite{NWW}. The finite case follows from the realization of all finite degree sets containing zero \cite[Theorem 1.5]{circle}. The five-dimensional specialization gives an affirmative answer to Neofytidis--Sun--Tian--Wang--Wang, Question 2.5(2) \cite{NSTWW}. For example $\{0,6,12,24,48,\ldots\}$ requires control of the initial term: multiplying the group $\langle2\rangle$ by $6$ before intersecting with the integers would also allow $3$. Theorem~\ref{vD26:thm:scale} multiplies the integer spectrum after this intersection.

\begin{corollary}\label{vD26:cor:residue}
For every modulus $q\ge1$ and residue $b$, the entire class $b+q\Z$ together with zero, and also its positive part together with zero, are full mapping-degree sets of closed smooth eight-manifold pairs. Every nonzero degree has a covering representative.
\end{corollary}
\begin{proof}
Put $g=\gcd(b,q)$, $u=q/g$, and choose any positive representative $v$ of $b/g$ modulo $u$ coprime to $u$. For $u=1$ take $v=1$. In the group of nonzero rationals having valuation zero at all primes dividing $u$, take $H$ to be the kernel of reduction into $(\Z/u)^\times$. For $u=1$ this is $\Q^\times$. Then $d/v\in H$ for a nonzero integer $d$ precisely when $d\equiv v\bmod u$. The tower gives this condition with $m=v,n=1$. Applying Theorem~\ref{vD26:thm:scale} with $a=g$ gives the desired residue class. Replacing $H$ by $H\cap\Q_{>0}$ realizes the positive part.
\end{proof}

\part{Arbitrary monoids on fixed prime support}

\section{The classification}
For $n\in\Z\setminus\{0\}$ write $\supp(n)=\{p:p\mid n\}$. Write $D(X)$ for all signed degrees of continuous self-maps of an oriented closed connected manifold $X$.
\begin{theorem}\label{vD27:thm:main}
For every finite set of primes $P$ there is an integer $d(P)$ with the following property. Let $S\subseteq\{n\in\Z\setminus\{0\}:\supp(n)\subseteq P\}$. Then the following are equivalent.
\begin{enumerate}
\item $S$ is a computably enumerable multiplicative monoid containing $1$.
\item $D(X)=\{0\}\cup S$ for a closed connected oriented smooth manifold $X$ of dimension $d(P)$, and every member of $S$ occurs as the degree of a smooth regular covering with abelian deck group.
\item $D(Y)=\{0\}\cup S$ for some closed connected oriented topological manifold $Y$.
\end{enumerate}
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}p{.38\linewidth}@{\hspace{.04\linewidth}}p{.52\linewidth}@{}}
\hline
\textbf{Allowed arithmetic} & \textbf{Consequence for one manifold}\\[2pt]\hline
An enumerable multiplicative monoid on a fixed finite prime set & Every member and both prescribed signs are realized at once (Theorem~\ref{vD27:thm:main}).\\[3pt]
Two available primes & Halting-complete degree membership can occur on an explicitly indexed sequence (Corollary~\ref{vD27:cor:two}).\\[3pt]
\hline
\end{tabular}
\end{center}

The implication from (3) to (1) uses the general upper bound of L\"oh--Uschold \cite[Proposition A.1]{LU}, valid for closed topological manifolds. On a finite simplicial model of the homotopy type with its transported fundamental class, enumerate simplicial maps after subdivisions and compute their degrees. Composition and the identity account for multiplication and the unit. Our converse uses the transfer theorem proved in Section~\ref{vD27:app:matrix}. If $H\le\GL_r(\Z[P^{-1}])$ is a computably enumerable subgroup, the integers
\[
   \{0\}\cup\{\det A:A\in H\cap M_r(\Z)\}
\]
are all self-mapping degrees of a single closed connected oriented smooth manifold, with abelian covering representatives in every nonzero degree. Its dimension can be fixed in terms of $r$, independently of the generators or the enumerator for $H$. We prove the full arithmetic assertion needed for this application. This resolves the self-mapping realization problem in \cite[Problem 1.5]{N} throughout each finite set of allowed prime divisors. For $P=\varnothing$ use the construction for $P=\{2\}$ restricted to $S\subseteq\{1,-1\}$.

On a single prime, the topological constraints admit an elementary picture. The submonoid generated by $2^2$ and $2^3$ has exponent set
\[
   \{2a+3b:a,b\ge0\}=\{0,2,3,4,\ldots\}.
\]
Thus degree $2$ can fail even when every higher positive power of $2$ occurs. For infinitely many generators an integer matrix representing a word could a priori be integral after an inverse letter cancels denominators. Lemma~\ref{vD27:lem:letters} excludes just this possibility by comparing displacement in the lattice tree with the valuation of the determinant.

\section{Recognizing positive words over one prime}
The positive-word test and the realization of a matrix group by
mapping degrees also enter the double-cover construction of
\cite{CoverTables}. We include the arguments here. The point for
finite prime support is to combine several local tests with a single
encoding of the exponent vector.

\begin{lemma}\label{vD27:lem:letters}
Given a prime $p$ and a finite alphabet of size $a$, one can choose a common integer $L$ sufficiently large and give each letter either weight $L$ or weight $L+1$, in any desired assignment. There are matrices $A_i\in M_2(\Z)\cap\GL_2(\Z[1/p])$ of determinant $p^{\ell_i}$ for the letter weights $\ell_i$, such that the $A_i$ freely generate a group. An element in that group is an integral matrix exactly when its reduced word contains only positive letters, including the empty word.
\end{lemma}
\begin{proof}
Index the letters by $i=1,\ldots,a$, set $x_i=pi$, and put
\[
 U_i=\begin{pmatrix}1&x_i\\x_i&1+x_i^2\end{pmatrix},\qquad
 A_i=U_i\begin{pmatrix}p^{\ell_i}&0\\0&1\end{pmatrix}U_i^{-1}.
\]
Use the Bruhat--Tits tree of homothety classes of lattices in $\Q_p^2$, with base vertex $o=[\Z_p^2]$ \cite{Serre}. If $g$ has elementary divisor exponents $b_1\le b_2$, then $d(o,go)=b_2-b_1$ and $v_p(\det g)=b_1+b_2$. Hence $g$ is integral at $p$ exactly when its displacement is at most the determinant valuation. These matrices and their inverses are integral away from $p$.

The positive and negative steps for generator $i$ have length $\ell_i$ and start towards its second and first column lines in $U_i$, respectively. Indeed their primitive lattice representatives at depth $j\le\ell_i$ have the form $\Z_p v+p^j\Z_p^2$, where $v$ is the appropriate column of $U_i$. The first-column lines all reduce to $(1,0)$ modulo $p$ and the second-column lines to $(0,1)$. Within either set the lines are distinct. In the second set this follows from
\[
 x_i(1+x_j^2)-x_j(1+x_i^2)=(x_i-x_j)(1-x_ix_j).
\]
For distinct indices the intersection of two initial ray segments of the same kind therefore has length at most $c=\max_{i\ne j}v_p(x_i-x_j)$, taking $c=0$ for one letter. Any $L>2c$ suffices.

Follow the path of successive partial products of a freely reduced word. At a turn between equally signed letters the preceding incoming path, translated back and reversed, starts in the opposite residue direction from the outgoing one. No edge cancels. At a turn between opposite signs the indices differ, so at most $c$ edges cancel from either side. Every original step has length greater than $2c$. Consequently trimming at every turn leaves part of each step, and the resulting reduced path is the geodesic in the tree. In particular each nonempty reduced word moves $o$, proving freeness. If $m$ letters have negative sign, there are at most $2m$ turns with cancellation. Write $C$ for the sum of the numbers of edges cancelled on one side of those turns. The displacement is $\sum\ell_i-2C$, with multiplicities, while the determinant valuation is $\sum\ell_i-2\sum_{\rm negative}\ell_i$. For $m>0$ we have $C\le2mc<\sum_{\rm negative}\ell_i$. Thus the lattice test for integrality fails. Positive words are products of integral matrices.
\end{proof}

\section{Encoding the monoid}
\begin{lemma}\label{vD27:lem:words}
Let $P=\{p_1,\ldots,p_t\}\ne\varnothing$. Fix a total order on $P$. To each signed $P$-supported integer $s$ with $\max_{p\in P}v_p(s)=n$ sufficiently large, assign a word $w_s$ of weight $n$ over a fixed finite alphabet of weights $L,L+1$. This can be done effectively so that, for any subset of these words, the subgroup they generate in the free group meets the positive word monoid exactly in the positive monoid they generate. They freely generate that subgroup. The threshold and alphabet may be chosen uniformly over the signed integers in question.
\end{lemma}
\begin{proof}
Encode the sign and the ordered tuple $(v_{p_i}(s))$ by a binary prefix-free string $u_s$. For instance use one sign bit and, for each $v$, write the binary expansion of $v+1$ preceded by its length in unary with a terminating zero. With fixed $t$, the strings have length $O_t(\log(n+2))$. Full strings are prefix-free because the parser reads precisely $t$ integers and one sign. Use five letters: the two binary letters, a separator $C$, and two padding letters $D,E$. Give $E$ weight $L+1$ and all others weight $L$. Put
\[
       w_s=u_s\ C\ b_s\ C\ \operatorname{rev}(u_s).
\]
Choose $b_s$ over $D,E$ to make the total weight exactly $n$. The remaining weight is $n-2L(|u_s|+1)$. It exceeds $L(L-1)$ for all sufficiently large $n$ uniformly. Every integer $m\ge L(L-1)$ is a nonnegative combination of $L$ and $L+1$: writing $m=qL+r$, $0\le r<L$, take $r$ copies of $L+1$ and $q-r$ copies of $L$.

In a reduced word on the $w_s^{\pm1}$, adjacent, oppositely signed, distinct symbols can only cancel along their common prefix or common suffix, before either central separator is reached. This follows from prefix-freeness of the $u_s$ and suffix-freeness of their reversals. Equal signs give no cancellation. Trimming simultaneously at the two ends of each symbol leaves its two separators, so no later cancellation can remove the middle of a symbol. Every inverse symbol leaves a negative letter in the reduced ambient word. This proves both assertions, and the same argument applies to every sublist.
\end{proof}

\begin{theorem}\label{vD27:thm:arithmetic}
For fixed finite nonempty $P$ there is an $r=r(P)$ such that each monoid $S$ in Theorem~\ref{vD27:thm:main}(1) is precisely $\{\det A:A\in H\cap M_r(\Z)\}$ for a computably enumerable subgroup $H\le\GL_r(\Z[P^{-1}])$. Given the enumerator of $S$, the subgroup has a uniform enumeration.
\end{theorem}
\begin{proof}
Use one two-dimensional block for each $p\in P$, with Lemma~\ref{vD27:lem:letters} using the five-letter alphabet of Lemma~\ref{vD27:lem:words}. Choose the same $L$ for all primes by taking the maximum of the finite bounds on cancellation. Choose one common threshold $N$ for the word construction. Use a further scalar block, a scalar sign block, and one scalar block for each possible small signed $P$-supported integer $s$ of absolute value at least two whose largest exponent is below $N$. There are finitely many such blocks. In fact $c\le3$ for the five indices at every prime, so $L=7$ works universally. The bound on binary code length and the number of small blocks (at most $2N^t$) depend only on $t=|P|$. By padding with identity coordinates the dimension $d(P)$ in Theorem~\ref{vD27:thm:main} can therefore be chosen to depend only on the number of allowed primes.

For each large $s$ appearing in the enumeration of $S$, let its assigned prime $p$ be the first prime attaining its largest exponent $n$. Insert the generator which acts in the $p$-block by the word $w_s$ in the five matrices for $p$, in the common scalar block by $s/p^n$, and identically elsewhere. For an enumerated small $s$ of absolute value at least two, insert just multiplication by $s$ in its own scalar block. If $-1$ occurs, insert multiplication by $-1$ in the sign block. These integral matrices have determinants $s$ as required. Their inverses lie in the same localization. Enumerating finite products and inverses gives $H$. Every $s\in S$ is the determinant of an integral element.

For the converse, take a word in the generators and their inverses whose matrix is integral. The total exponent of every small signed generator is nonnegative, since that generator occupies its own scalar coordinate and has absolute value greater than one. For a prime $p$, project the word onto its $p$-block, thereby deleting the symbols assigned to other primes and the scalar generators. Freely reduce it on the symbols $w_s$ assigned to $p$. Integrality and Lemma~\ref{vD27:lem:letters} force its ambient reduced word on the five matrix letters to be positive. Lemma~\ref{vD27:lem:words} then forces the reduced word on the $w_s$ to be positive. In particular each generator assigned to this prime had nonnegative total exponent in the original word: deletion of unrelated symbols and free cancellation preserve these exponent sums. This holds for every prime. The determinant is multiplicative, so it belongs to $S$, with the independent sign factor permitted precisely when $-1\in S$. The converse actually needs only the private blocks, since the remaining scalar already integrates once all exponent sums are nonnegative. The dimension is uniform as claimed.
\end{proof}

Applying the matrix transfer theorem to Theorem~\ref{vD27:thm:arithmetic} proves Theorem~\ref{vD27:thm:main}. For fixed $P$ one may choose the smooth fibre, the fundamental group of the total space and all its integral homology groups simultaneously for every $S$. Indeed the construction uses the one ambient group $\GL_r(\Z[P^{-1}])$, so the uniform family in Section~\ref{vD27:app:matrix} applies; all the manifolds arise as pullbacks of one fixed smooth bundle along graphs of integral torus automorphisms. The low-dimensional examples below use smaller matrices.

\section{Two primes suffice for arbitrary enumerable information}
\begin{corollary}\label{vD27:cor:two}
There is a fixed dimension in which, for each computably enumerable $E\subseteq\N_{>0}$, one closed smooth manifold has precisely the degree set
\[
       \{0\}\ \cup\ \langle 2\cdot3^j:j\in E\rangle .
\]
Its nonzero degrees are positive and it has no prime self-degree. Degree $2\cdot3^j$ occurs exactly when $j\in E$. Its entire degree set has the Turing degree of $E$, even when $E$ is halting-complete.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{vD27:thm:main} to the indicated monoid. A product with $2$-adic valuation one consists of a single generator. For the reverse reduction, a positive input $2^a3^b$ with $a>0$ is accepted just when $b$ is a sum of $a$ members of $E$ in $[1,b]$, a finite test relative to $E$. Factorization, the identity and the sign take care of the other inputs.
\end{proof}
\begin{corollary}\label{vD27:cor:dim}
With the prime $5$ in place of $3$ in Corollary~\ref{vD27:cor:two}, dimension $22$ works for every $E$. In particular one closed smooth $22$-manifold has no prime degree and has a halting-complete degree test on the integers $2\cdot5^j$.
\end{corollary}
\begin{proof}
Here the matrix size before the transfer theorem is just two. In $\mathbb P^1(\mathbb F_5)$ choose three ordered pairs partitioning its six points into pairs. Lift the pairs to the projective columns of $U_A,U_B,U_C\in\mathrm{SL}_2(\Z)$. This is possible by scaling a column modulo $5$ to normalize the determinant and the surjection $\mathrm{SL}_2(\Z)\to\mathrm{SL}_2(\mathbb F_5)$. Assign to the letters $A,B,C$ the conjugates by these $U$ of $\operatorname{diag}(5,1),\operatorname{diag}(5,2),\operatorname{diag}(5,2)$, respectively. In the tree at $5$, the six oriented steps have length one and distinct initial directions. Thus every freely reduced word gives a geodesic of length its number of letters. Its determinant valuation at $5$ is its signed length, so integrality at $5$ holds precisely for positive reduced words. Such words are integral globally because all three forward matrices are integral.

Form a labelled graph with vertices the integers and an $A$-edge from $h$ to $h+1$ for each $h$. For $2i+1\in E$ add a $B$-edge from $i$ to $-i$; for $2i+2\in E$ add a $C$-edge from $i$ to $-i-1$, where $i\ge0$. Each letter occurs at most once as an incoming or outgoing edge of a given vertex. Hence the graph immerses in the three-petal rose and embeds its based fundamental group into the free group. Using the $A$-line as spanning tree, the image subgroup is generated by the positive chord loops $A^i B A^i$ and $A^i C A^{i+1}$ as specified by $E$. It is computably enumerable. Moreover every positive closed path based at zero splits at successive returns to zero into just those chord loops: it travels right, takes one chord from a nonnegative to a nonpositive vertex, and travels right to zero. The loop $B$ at zero, if present, is included.

It follows that the integral matrices of this subgroup are exactly the positive products of the chosen chord loops. A chord loop for $j$ has $j$ positive letters, exactly one of which has the additional determinant factor two. Its determinant is $2\cdot5^j$. Apply the size-two enumerable matrix transfer, which gives dimension $22$.
\end{proof}

These examples include monoids beyond finite products of integer traces of rational multiplicative subgroups. In the case $E=\N_{>0}$, if such a product realized the monoid, every factor would itself lie in it. Each $2\cdot3^j$ would have to belong to a single factor, by its $2$-adic valuation. A single saturated factor cannot contain $2\cdot3^i$ and $2\cdot3^j$ for $i<j$, since it would contain $3^{j-i}$. Finitely many factors cannot cover all $j$. The matrix construction therefore contributes an essential new case beyond the low-dimensional product realization by Corollary~\ref{v238:c:monoid}.

\begin{corollary}\label{vD27:cor:threshold}
One prime suffices for neither a nonrealizable signed monoid nor a nonrecursive realizable one. Two primes suffice for both.
\end{corollary}
\begin{proof}
On one prime every signed multiplicative monoid is finitely generated: if it has a nonunit, choose a positive power $p^b$ in it (square a nonunit if needed), and use $p^b$ and the element of least exponent in each occupied sign and residue class modulo $b$. The remaining case is a subgroup of $\{1,-1\}$. Every one-prime monoid is therefore realized by the low-dimensional theorem. On two primes take $E$ to be the complement of the halting set. The monoid in Corollary~\ref{vD27:cor:two} is then explicitly nonenumerable, since prime factorization detects its generators on the given composite inputs, and hence cannot be the self-degree set of any closed connected oriented topological manifold. This gives a concrete obstruction of the kind requested in \cite[Question 2.4]{N}. In the opposite direction a halting-complete $E$ gives a realizable monoid with undecidable membership on precisely the same sequence of inputs.
\end{proof}

For example the exceptional set $\{0,1,4,8,16,\ldots\}$ occurs in dimension six by Corollary~\ref{v238:c:monoid}. The finite-prime hypothesis enters in the number of matrix coordinates
used to read the valuations. It is not a bound on the number of generators.
For instance, the antichain of generators in Corollary~\ref{vD27:cor:two}
is infinite whenever $E$ is infinite.

\begin{research}
Is every computably enumerable monoid of nonzero integers, with no restriction on prime support, the full nonzero self-degree set of a closed smooth manifold?
\end{research}

\section{Decision problems for the entire degree set}
\begin{corollary}\label{vD27:cor:hierarchy}
Equality and inclusion of positive self-mapping degree sets of two given closed oriented triangulated manifolds are $\Pi^0_2$-complete on promised manifold inputs. Decidability of the positive degree set of one such input is $\Sigma^0_3$-complete, and existence of a degree greater than one is $\Sigma^0_1$-complete. Hardness already holds among closed smooth $22$-manifolds with one fixed fundamental group and the same integral homology groups, with all positive degrees supported on $2,5$ and no prime degree.
\end{corollary}
\begin{proof}
Use the uniform version of the matrix transfer of Section~\ref{vD27:app:matrix}. For a fixed finitely generated ambient matrix group it realizes all c.e. subgroups from an effective list using one fixed smooth fibre and group. The row varies only by precomposition of some section maps $T^r\to B$ with an effectively supplied unimodular integer matrix. The fixed group encodes all rows by one application of Higman's embedding theorem; images of its finite generating list may be hardcoded. Corollary~\ref{vD27:cor:dim} applies with the same three matrices for every enumeration of $E$.

We detail why this uniformity applies to triangulated inputs. In the bundle construction the finitely many reference section maps can be chosen with pairwise disjoint compact images in $B$, by general position since $\dim B>2r$. Enclose them in disjoint compact smooth codimension-zero regions with boundary $O_i\subset B$. The complement region times $T^r$, and each of the spliced pieces over $O_i\times T^r$, have fixed smooth types with fixed boundary products $\partial O_i\times T^r$. Changing a section by precomposition with a unimodular torus map changes its piece by the product change of time coordinates. Thus on these fixed pieces only the boundary gluings change, by the identity on $\partial O_i$ times the specified linear torus automorphism or its inverse. Fix finite triangulations of the pieces once, compatible with the product PL structures on the boundaries; collars allow predetermined boundary triangulations. In the usual torus triangulation an integer linear torus automorphism is effectively piecewise linear (subdivide along the inverse images of target simplices in a fundamental cube). Common subdivisions and triangulated mapping cylinders of the boundary homeomorphisms produce a finite oriented triangulation of the glued manifold uniformly in the matrix. This is an existence of a single algorithm for the fixed family, without any complexity bound for its size.

For program $e$ let $W_e$ be its enumerable set of positive integers and take $E=W_e$. The degree sets $D_e$ constructed above satisfy $D_e\subseteq D_f$ exactly when $W_e\subseteq W_f$, as seen on $2\cdot5^j$ and by taking products. Equality follows in both directions as well. The whole $D_e$ is Turing equivalent to $W_e$, and has a degree greater than one precisely when $W_e$ is nonempty. The corresponding classical index sets of enumerable sets have respectively the stated complete levels \cite{Soare}. For the upper bounds one uniformly enumerates degrees by simplicial approximation, applies the usual quantifier descriptions of inclusion, equality and recursiveness of c.e. sets, and searches the enumeration for a value greater than one. These arguments work on every promised finite oriented manifold input.
\end{proof}

\section{From rational matrices to mapping degrees}\label{vD27:app:matrix}
For equally dimensional closed connected oriented manifolds, write $D(M,N)$ for the signed degrees of continuous maps $M\to N$. Fix $k\ge1$, put $b(k)=4\lceil(2k+4)/4\rceil$, and use column vectors for $\Z^k$. A nonsingular integral matrix need only be invertible over $\Q$.
\begin{theorem}\label{vD27:thm:matrix}
Let $H=\bigcap_{j=1}^s H_j$, where $s\ge1$ and each $H_j\le\GL_k(\Q)$ is finitely generated. There is a closed connected oriented smooth manifold $M$ of dimension $b(k)+k$, fibred over $T^k=\R^k/\Z^k$, whose projection identifies $H_1(M;\Z)/\tor$ with $\Z^k$. In the induced coordinates, the endomorphisms on this group arising from maps of nonzero degree are exactly
\[
                    H\cap\Mat_k(\Z).
\]
The degree of each such map equals the determinant of its action. Every listed matrix occurs by a smooth regular self-cover with deck group $\Z^k/K\Z^k$, where $K$ is its matrix.

More generally let $M_U$ be the pullback of $M$ by the time-torus cover induced by any nonsingular integral $U$, orienting its base by the domain coordinates. Between $M_U$ and $M_V$, the possible free-abelianization actions of maps of nonzero degree are precisely
\begin{equation}\label{vD27:eq:inter}
 K\in\Mat_k(\Z),\qquad \det K\ne0,\qquad VKU^{-1}\in H .
\end{equation}
Each has signed degree $\det K$ and a smooth regular abelian covering representative.
\end{theorem}
\begin{theorem}\label{vD27:thm:ce}
Let $S$ be a computably enumerable subgroup of a finitely generated group $G_0\le\GL_k(\Q)$. One closed connected oriented smooth manifold, of dimension $b(k+4)+k+4$, has
\[
 D(M,M)=\{0\}\cup\{\det A:A\in S\cap\Mat_k(\Z)\}.
\]
Its nonzero-degree maps induce block diagonal matrices on the free abelianization. Their first $k$ coordinates realize exactly $S\cap\Mat_k(\Z)$, their remaining four coordinates have determinant one, and each realized full action has an abelian covering representative.
\end{theorem}
\subsection*{Marked lattices in a finitely presented group}
Choose an integer $P\ge2$ clearing all denominators of a finite list of generators of all $H_j$ and their inverses. Fix a prime $q\nmid P$. For each $j$ form two groups, with $D=P$ and $D=Pq$ respectively,
\[
 J_{j,D}=\Z[1/D]^k\rtimes(\Z\times F_{r_j}).
\]
The $\Z$ generator acts by $D I_k$, and the free generators of $F_{r_j}$ act by the chosen matrices generating $H_j$. Let $\theta_{j,D}:\Z^k\hookrightarrow J_{j,D}$ be the ordinary lattice of translations. Conjugation on translations is precisely the given linear action of the semidirect product. In particular the actions on the rational span available by conjugation are
\[
                  D^{\Z}H_j.
\]
Each of these actions is defined on all translations, even for a word with nonintegral intermediate matrices. The simultaneous intersection of all these matrix groups is $H$. Indeed every matrix in $P^{\Z}H_j$ has determinant a $q$-adic unit, since the generating matrices and their inverses are integral at $q$. For $(Pq)^t h$ with $h\in H_j$ this determinant has $q$-adic valuation $kt$. Thus a matrix passing both tests has $t=0$ in the second expression.

Each $J_{j,D}$ has a finite classifying space of dimension at most $k+2$. The mapping torus of multiplication by $D$ on $T^k$ has group $\Z[1/D]^k\rtimes\Z$ (choose the sign of the stable letter accordingly). Its infinite cyclic cover is the bi-infinite mapping telescope of this torus map. Every sphere of dimension $i\ge2$ in the telescope lies in a finite segment, which retracts onto a torus; hence its higher homotopy groups vanish. Each matrix from the free group induces an automorphism of this semidirect product fixing the stable letter. The associated homotopy equivalence of the finite classifying space gives a mapping cylinder for one loop of a bouquet. The resulting graph of spaces has the required fundamental group. Its universal cover is a tree of contractible vertex and edge spaces, hence is contractible. This proves the bound.

Let $J$ be the free product of these $2s$ groups, with all copies distinct. Its finite classifying space also satisfies the dimension bound. Use the explicit embedding of Bridson and Short \cite[Theorem A]{BS} to embed $J$ into a finitely presented group $\Gamma$ that is complete and Hopfian, has finite abelianization and admits a finite classifying space of dimension at most $k+2$. We record the conjugacy property needed here. In the preliminary steps of that construction $J$ is a free factor of the enlarged vertex group. At the final step the new group is
\[
                   A_1*_{F_1} J' *_{F_2} A_2 ,
\]
with each edge group malnormal in its exterior vertex $A_i$. If $g$ conjugates a nontrivial subgroup of the central vertex group into that vertex group, it belongs to the central vertex group. Indeed the subgroup fixes both central vertices in the Bass--Serre tree, hence the path between them. A path between distinct central vertices contains two distinct edges at an exterior vertex. Their stabilizers intersect trivially by malnormality. Free factors also satisfy malnormality, so this property descends to the original $J$ and each $J_{j,D}$. In particular no nontrivial subgroup of one marked translation group can be conjugated into another. A conjugator between nontrivial subgroups in the same marked factor lies in it. This proves the needed statement for simultaneous conjugacy of a tuple.

For clarity, the two exterior groups in the Hopfian construction in \cite[proof of Theorem A]{BS} may be chosen with property FA, generate $\Gamma$, and have nontrivial common subgroup. In a free splitting they each fix a vertex, and the common subgroup forces their fixed vertices to agree. Thus $\Gamma$ is freely indecomposable. Their finitely generated abelianizations are finite by FA and generate the abelianization of $\Gamma$. The amalgam above gives a nontrivial splitting of $\Gamma$ over a free subgroup.

\subsection*{The manifold and the module of a lifted section}
Put $b=b(k)$. Realize a finite simplicial model of the classifying space of $\Gamma$ of dimension at most $k+2$ in $\R^{b+1}$ by general position; one can use a simplicial model up to homotopy of the same dimension by replacing the finite cell attachments with simplicial mapping cylinders. Let $B_0^b$ be the smoothed boundary of a regular neighbourhood $N$ (see \cite{Hirsch}). In its handle decomposition $N$ has handles up to index $k+2$. Thus the relative dual handles for $(N,B_0)$ have indices at least $b-k-1\ge k+3$. In particular $\pi_1B_0=\Gamma$ and $B_0\to K(\Gamma,1)$ induces isomorphisms through degree $k+1$. Removing an open $b$-ball leaves this range unchanged. Hence maps from $T^k$ to the punctured $B_0$ are classified, up to free homotopy, by conjugacy of their induced homomorphisms: representatives and the homotopies between them lift by cellular obstruction theory in dimensions $k$ and $k+1$.

Let $Q$ be the product of $b/4$ copies of a fake projective plane. This is an oriented closed aspherical $b$-manifold of positive simplicial volume by the product inequality and negative sectional curvature of each factor. Its group $L$ is centreless and Hopfian, being a product of finitely generated residually finite centreless linear groups, and $b_1(Q)=0$. Its signature is nonzero, by multiplicativity and the definite one-dimensional intersection form of a fake plane. Each automorphism of $L$ therefore preserves $[Q]$, as it is realized on $Q$ by a homotopy equivalence. The group cannot split nontrivially over a free group: in a reduced amalgam the vertex groups have infinite index, so their $H_b$ vanish by passage to the noncompact aspherical covers; for an HNN extension the exponent homomorphism gives the same infinite-index assertion. The edge group has $H_{b-1}=0$. The Bass--Serre sequence would force $H_b(L)=0$.

Set $B=B_0\#Q$ and $G=\Gamma*L$. As the two factors are freely indecomposable and have different splitting properties, the Grushko theorem makes each conjugacy class of factors characteristic. The group $G$ is centreless, has finite abelianization and is Hopfian by Dey--Neumann \cite{DN}. Thus any surjective endomorphism of $\Delta=G\times\Z^k$ induces an automorphism on the centreless quotient $G$, and splits as an automorphism of $G$ and one of the central $\Z^k$. Here $\operatorname{Hom}(G,\Z)=0$ removes the possible off-diagonal term.

For each index $i=(j,D)$ represent $\theta_i$ by a smooth map $s_i:T^k\to B_0\setminus\operatorname{int}D^b$. Arrange that the sections $t\mapsto(s_i(t),t)$ in $B\times T^k$ are disjoint: equality of two values at a common $t$ has codimension $b>k$. The vertical normal bundle is $s_i^*TB_0$. Fix a stable trivialization of $TB_0$, available from the regular-neighbourhood construction in Euclidean space. It specifies one homotopy class of ordinary framings on every such section and throughout every homotopy used below. Indeed the inclusion $\mathrm{SO}(b)\to\mathrm{SO}$ is an isomorphism on homotopy groups through degree $b-2$ and a surjection one degree higher; the source dimensions $k,k+1$ lie in this stable range. This also gives compatibility with pullback.

Write $P_0=S^2\times S^{b-2}$, with $P_0^\circ$ the complement of an open ball. Along each section replace its family of framed vertical disks by $P_0^\circ\times T^k$. The boundary clutching in the vertical direction is the one for the oriented connected sum. The resulting smooth bundle $M\to T^k$ has fibre $B\#(\#_{i} P_0)$. For nonsingular integral $U$ its pullback $M_U$ has sections represented by $s_i(Ut)$. Its fundamental group is $\Delta$, by general position for the complement and van Kampen along $S^{b-1}\times T^k$. A map $\rho_U:M_U\to Q$ pinches the inserted pieces into their disk tubes and pinches $B_0$ out of $B$. On the fundamental group it is the projection $\Delta\to L$. It takes an oriented fibre class $F_U$ to $[Q]$ with degree one. The class $F_U$ is primitive since $[Q]$ is primitive, and its singular $\ell^1$ seminorm is positive and finite. For all $U$ these seminorms agree. Under the pullback cover $M_U\to M$ the oriented fibre pushes forward to $F_I$, and the transfer sends $F_I$ to $|\det U| F_U$ by summing its lifted fibres. Apply the norm bounds for pushforward and transfer in the two directions.

Put $V_0=H_2(\widetilde B;\Q)$. The second homology of the universal cover is the following $\Delta$-module:
\begin{equation}\label{vD27:eq:module}
 H_2(\widetilde M_U;\Q)=V_0\oplus\bigoplus_i
          \Q[\Delta/L_{i,U}],\qquad
 L_{i,U}=\{(\theta_i(Uv),v):v\in\Z^k\}.
\end{equation}
The displayed permutation modules consist of finite formal sums of cosets. Indeed the graph groups inject through the time projection. Upstairs, the interfaces are copies of $S^{b-1}\times\R^k$, with zero first and second homology. The removed pieces are contractible, and the inserted copies of $P_0^\circ\times\R^k$ have $H_2=\Q$ since $b\ge8$. Equivariant Mayer--Vietoris gives \eqref{vD27:eq:module}, the isotropy acting trivially by translation on the time coordinate of each product piece. All central time translations act trivially on $V_0$. Each nonzero such translation has only infinite orbits on each coset set, since $\theta_i U$ is injective.

\subsection*{Necessity and realization of the matrix action}
Let $f:M_U\to M_V$ have nonzero degree $d$, with $K$ its action on the free abelianization in the given coordinates. The top class of the base torus is the product of its $k$ degree-one classes. The projection formula therefore gives
\[
                         (\det K) f_*F_U=d F_V .
\]
Since $F_V$ is primitive, $d/\det K$ is a nonzero integer, and the common positive fibre seminorm forces its absolute value to be one. The map lifts to the cover of its target for the central lattice $K\Z^k$, of index $|\det K|$, with degree of absolute value one. Such a lift induces a surjection on fundamental groups: its image cover must be finite by top homology, and its index divides one. Both source and lifted target groups are isomorphic to $\Delta$. Hopficity and the splitting above show that the original group map in normalized coordinates has the form $(\alpha,K)$ for an automorphism $\alpha$ of $G$. By Grushko and completeness of $\Gamma$, its restriction to $\Gamma$ agrees with conjugation in $G$. On quotienting out that factor and the time group its induced automorphism of $L$ preserves $[Q]$. By asphericity, $\rho_Vf$ is homotopic to $h\rho_U$ with $h:Q\to Q$ the automorphism's realizing equivalence. Applying this identity to the fibre class yields $d=\det K$, with sign.

The induced map of universal covers is proper and has degree $\pm1$. Indeed it is the pullback of the degree-one-in-absolute-value lift under a target universal cover, since the lift induces an isomorphism on fundamental groups. Properness follows by expressing the pullback over the compact domain, and local degrees at a regular value agree before and after lifting. Compactly supported Poincar\'e duality and the projection formula then make its map on ordinary $H_2(-;\Q)$ surjective. This map is equivariant for $(\alpha,K)$ in the original target coordinates.

Fix a target permutation summand for index $i$. Projection of the surjection to this summand kills $V_0$, because $K\Z^k$ contains nonzero time vectors, which have no finite orbits there. Hence some source coset vector from a summand indexed by $i'$ maps to a nonzero finite sum. Conjugating the stabilizers to account for the chosen source and target cosets, its finite support gives a finite-index sublattice $E\subseteq\Z^k$ and a single $g\in G$ such that
\[
              \alpha(\theta_{i'}(Uv))=g\theta_i(VKv)g^{-1}
                        \qquad (v\in E).
\]
Indeed the stabilizer of one member of the support has finite index, and comparison of time coordinates gives $Kv$ on the right. The inner restriction of $\alpha$ removes it from the expression after changing $g$. Malnormality of the free factors, including at the two exterior vertices of the displayed amalgam, forces $i'=i$ and gives the simultaneous conjugation in $J_i$. Comparing linear transformations of the full-rank rational vector space shows $VKU^{-1}\in D^\Z H_j$ (inverting the conjugator if necessary). This holds for every target summand, so the two choices of $D$ force $VKU^{-1}\in H$.

Conversely if \eqref{vD27:eq:inter} holds, conjugation in each $J_i$ identifies the two full homomorphisms $\theta_i U$ and $\theta_i VK$, including when the intermediate rational matrices had denominators. The associated sections in the pullback coordinate model $M_{VK}$ and those defining $M_U$ are homotopic in the punctured $B_0$. Perturb the simultaneous homotopies relative to the ends so no two section values coincide at a common space-time parameter: the codimension of each coincidence is $b>k+1$. They give an isotopy through disjoint graphs. Our fixed stable frame yields a homotopy of their vertical tube framings. Extending a velocity field along each family of disjoint tubes by a cutoff gives a fibrewise isotopy extension. Consequently $M_U$ and $M_{VK}$ are fibrewise diffeomorphic over the identity with fibre orientation preserved. Compose with the pullback covering $M_{VK}\to M_V$ over the time-torus map $K$. Its signed degree is $\det K$, it induces precisely $K$, and the deck group is $\Z^k/K\Z^k$. This proves Theorem~\ref{vD27:thm:matrix}.

\subsection*{Encoding a computably enumerable subgroup}
Write $G_0=\langle A_1,\ldots,A_m\rangle$. This rational matrix group admits a recursive presentation on these generators: enumerate the words that multiply to the identity. For any computably enumerable $S\le G_0$, the inverse image of $S$ in the free group $F_m$ is computably enumerable by multiplying words and comparing to the enumerated matrices. Form the recursively presented HNN extension
\[
                 J=\langle G_0,t\mid t^{-1}xt=x\ (x\in S)\rangle .
\]
Britton's lemma gives $S=\{x\in G_0:xt=tx\text{ in }J\}$. Higman's embedding theorem \cite{Hig} places $J$ inside a finitely presented group $L=F_r/\langle\!\langle R\rangle\!\rangle$, with $R$ finite. Choose free words $a_i,c$ lifting the images of $A_i,t$. The fibre product
\[
                 P_L=\{(u,v)\in F_r^2:\bar u=\bar v\text{ in }L\}
\]
is finitely generated by the pairs $(x,x)$ for basis elements $x$ and $(1,r')$ for $r'\in R$: diagonal conjugates generate the normal closure in the second coordinate. This is Mihailova's construction \cite{Mih}. Fix a faithful representation $\sigma:F_r\hookrightarrow\SL_2(\Z)$, for instance via conjugates of one free generator by distinct powers of the other in Sanov's free subgroup.

In $\GL_{k+4}(\Q)$ take the following two finitely generated block diagonal subgroups:
\[
 \begin{split}
 H_1&=\langle\diag(A_i,\sigma(a_i),\sigma(c^{-1}a_ic)):1\le i\le m\rangle,\\
 H_2&=\{\diag(A,\sigma(u),\sigma(v)):A\in G_0,\ (u,v)\in P_L\}.
 \end{split}
\]
A word $w$ in the displayed generators of $H_1$ belongs to $H_2$ precisely when $w(A_i)$ commutes with $t$ in $L$, which by the embedding is equivalent to $w(A_i)\in S$. Thus the projection of $H_1\cap H_2$ onto the first block is exactly $S$. Both auxiliary blocks are always integral and unimodular. Consequently integrality and determinant of a full matrix are precisely integrality and determinant of its first block. Theorem~\ref{vD27:thm:matrix} in size $k+4$ proves Theorem~\ref{vD27:thm:ce}.

One may take $G_0=\GL_k(\Z[1/P])$ for fixed $P$. This group is finitely generated: elementary row reduction over the localization of $\Z$ expresses it in elementary matrices and diagonal units. Integer elementary matrices, row permutations, a sign, and diagonal copies of the finitely many inverted primes and their inverses suffice. Conjugating an integer elementary matrix by these diagonal matrices puts arbitrary powers of the inverted primes in its denominators. In particular the theorem applies without a prescribed list of generators for the enumerable subgroup itself.
\begin{corollary}\label{vD27:cor:uniform}
Fix $G_0\le\GL_k(\Q)$ finitely generated and put $r=k+4$. All the manifolds realizing the enumerable subgroups $S\le G_0$ in Theorem~\ref{vD27:thm:ce} can be obtained from \emph{one smooth bundle} over $T^r\times T^r$ by pulling back along the graphs of integral torus automorphisms of determinant one. They have a common smooth fibre $Y$, the same finitely presented fundamental group and the integral homology groups of $Y\times T^r$. An enumeration index for the subgroup determines the integral automorphism computably, with constants fixed by $G_0$.
\end{corollary}
\begin{proof}
Enumerate all subgroups $S_e$ as the groups generated by the matrix words printed by programs $e$. Start with the multiple HNN extension of $G_0$ with one stable letter $t_e$ centralizing exactly $S_e$ in $G_0$. Britton's lemma gives these centralizers simultaneously. Killing $G_0$ retracts the extension onto the free subgroup with basis the $t_e$. Amalgamate this subgroup with its copy generated by $x^{-e}yx^e$ inside the free group on $x,y$. The original HNN extension embeds in the amalgam. Eliminating its stable letters gives a recursively presented group on the fixed finite generating set of $G_0$ and $x,y$. Apply Higman's theorem once to embed this group in a fixed finitely presented $L$. In a fixed free presentation of $L$ choose free lifts of all the finitely many generators. The words $c_e$ lifting $t_e$ are now computable from $e$.

Keep the fibre-product subgroup $H_2$ fixed. The first subgroup for row $e$ is
\[
  H_{1,e}=C_e^{-1}H_{1,*}C_e,\quad
  H_{1,*}=\langle\diag(A_i,\sigma(a_i),\sigma(a_i)):1\le i\le m\rangle,
       \quad C_e=\diag(I_k,I_2,\sigma(c_e)).
\]
The changing matrix $C_e$ is integral unimodular. Use the fixed pair of localization groups for $H_{1,*}$ and the fixed pair for $H_2$. In the first two graphs precompose $s_i$ by $C_e$, keeping the last two graphs fixed. In the conjugacy test this replaces $K$ for the first pair by $C_e K C_e^{-1}$, exactly imposing $K\in H_{1,e}$. All group presentations and the fibre remain fixed. Since $b(r)>2r$, general position can make the images of the four original $r$-tori pairwise disjoint in the punctured $B_0$. Thus the first two sections can be evaluated at $t$ and the last two at $u$ for every $(t,u)\in T^r\times T^r$. The same vertical surgeries give a single smooth bundle. Pullback by $u\mapsto(C_eu,u)$ gives the claimed row.

For completeness, the integral homology is independent of these reparametrizations. Fibrewise pinch maps to $B$ and each $P_0$ restrict to the connected-sum collapse maps on $Y$. For the map to a selected $P_0$, send the complement into the capping disk using a collar and keep the selected punctured piece. Pullbacks of the collapses from these factors split the cohomology restriction to the fibre, as a homomorphism of abelian groups: use the direct-sum decomposition in intermediate degrees, and the $B$ factor in degrees zero and $b$. In particular monodromy fixes the cohomology of the fibre integrally. The cohomology spectral sequence over $T^r$ then has $E_2=H^*(T^r;\Z)\otimes H^*(Y;\Z)$, as the torus has free integral homology. All generators from the fibre extend and the base classes pull back, so the spectral sequence collapses. Cupping base classes with the chosen homomorphic lifts of fibre classes gives a homomorphism inducing an isomorphism on every associated graded group. The filtration is finite, which proves the additive isomorphism, including its torsion. Integral Poincar\'e duality gives the homology assertion.
\end{proof}

\begin{research}
What is the least dimension in which positive degree membership for one closed manifold can be complete among computably enumerable sets while no prime occurs as a degree?
\end{research}

\end{document}